\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=25mm,vmargin=20mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb N}

\newcommand{\Z}{\mathbb Z}
\newcommand{\SA}{\Sigma_A}
\newcommand{\SB}{\Sigma_B}
\newcommand{\DA}{\Delta_A}
\newcommand{\DB}{\Delta_B}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\pp}{\mathfrak p}
\newcommand{\one}{\mathbf 1}

\newcommand{\cl}[1]{\overline{#1}}
\title{Automatic uniformity for Calder\'on--Mityagin pairs\\
and a Cantor test for failure}
\author{An Ju}
\date{January 4, 2027}
\begin{document}
\maketitle
\begin{abstract}
Suppose that each $K$-dominated pair of vectors in two Banach
couples can be realized by a bounded couple map. We prove that
one bound suffices if both sum spaces are weakly compactly
generated, in particular if they are separable. No density of the
intersections is needed. We also give a test without any size
hypothesis: failure of uniformity forces the finite optimal cost
to admit no finite Baire-measurable majorant on any open part of
a compact Cantor family of normalized pairs. Such families occur
arbitrarily near each normalized intersection vector paired with
zero. The proof encodes disjoint scale intervals in two directions,
averages finitely many realizations and repairs the two ends with
rank-one operators.
\end{abstract}

\section{Pointwise versus uniform realization}
Let $A=(A_0,A_1)$ and $B=(B_0,B_1)$ be Banach couples over the
same field, real or complex. Write $\DA=A_0\cap A_1$ and
$\SA=A_0+A_1$, with norm $K_A(1,\cdot)$ on the sum, where
\[
 K_A(t,x)=\inf_{x=x_0+x_1}(\|x_0\|_{A_0}+t\|x_1\|_{A_1}),\qquad t>0 .
\]
Use analogous notation for $B$. A couple map $T:A\to B$ is
linear on the sums and bounded on corresponding endpoints, with
$\|T\|$ the larger endpoint norm. Call $(x,y)\in\SA\times\SB$
\emph{dominated} if $K_B(t,y)\le K_A(t,x)$ for every $t>0$, and
\emph{normalized} if $\|x\|_{\SA}=1$. Set
\[
 \gamma(x,y)=\inf\{\|T\|:T:A\to B,\ Tx=y\},\qquad \inf\varnothing=\infty .
\]
The pointwise property means that $\gamma$ is finite on all
dominated pairs; uniformity means that it is bounded there.
This is equivalent to the existence of a common bound for actual
realizations, not necessarily the optimal bound.

For the relative terminology compare \cite{MS}. In the self
case $A=B$ these are the operator versions of the
Calder\'on--Mityagin (CM) properties in \cite[Definition 2.4]{ACN}.
The uniformity question is discussed in \cite[p.~234]{K}
and \cite[Section 7]{ACN}. The companion construction \cite{OC}
gives a negative answer in general. We prove positive results
by showing that any failure has severe consequences for the
regularity of the cost function. For a related one-directional
window argument with a fixed sequence target and an additional
measure hypothesis, see \cite[Sections 5--6]{UO}. We do not assume
that hypothesis here.

\begin{theorem}\label{thm:positive}
Suppose the pointwise property holds. Uniformity follows if
each of $\SA$ and $\SB$ has a linearly dense subset which
either is weakly compact or meets the nonzero set of each
continuous linear functional in at most countably many points.
The choices may differ between sums. In particular this holds
for two weakly compactly generated \textup{(WCG)} sums, hence
for two separable sums. Alternatively, a reflexive target sum
alone suffices, with arbitrary source.
\end{theorem}

Here linearly dense means that the closed linear span is the
whole space. For separable spaces simply take countable dense
sets. The hypotheses concern the sums, not the individual endpoints.
The bound may depend on the couples.

All category assertions below refer to the indicated relative
topology. A set has the Baire property (BP) if it differs from
an open set by a meager set. A real function is called
Baire-measurable here if inverse images of open sets have BP.
A Cantor set is a space homeomorphic to $\{0,1\}^{\N}$.

\begin{theorem}[Cantor test]\label{thm:cantor}
Assume the pointwise property but not uniformity. Then
$\DA,\DB\ne\{0\}$. For every $d\in\DA$ with $\|d\|_{\SA}=1$,
each sum-norm neighborhood of $(d,0)$ contains a compact
Cantor set $P$ of normalized dominated pairs such that, for
every finite $D$, the set
\[
 \{(x,y)\in P:\gamma(x,y)\le D\}
\]
contains no nonmeager subset of $P$ with BP. Equivalently, on
no nonempty relatively open part of $P$ does $\gamma$ admit a
finite Baire-measurable majorant.
\end{theorem}

For the equivalence, a finite majorant gives a countable cover
by BP sublevels, one nonmeager by Baire. Conversely, a nonmeager
BP subset of a sublevel is comeager in some nonempty open
piece; use the bound there except on the meager remainder,
where one can use $\gamma$ itself. Every subset of that
remainder has BP. Uniformity of course gives a constant majorant.

The main difficulty is to get a common bound on \emph{all}
scales from information on a comeager set of choices. We first
encode finitely or infinitely many scale tests in one vector
pair. We then choose several encodings so that at each useful
scale at most one misses the desired test. The scales not
reached this way have a different role: their endpoint budgets
let us correct the error directly.

\section{Endpoint facts and a sequence of obstructions}
Write $K_{A,n}=K_A(2^{-n},\cdot)$ for $n\in\Z$ and similarly for $B$.
Each is an equivalent norm on the sum. As $n$ increases,
$K_{A,n}$ decreases and $2^n K_{A,n}$ increases, both weakly.
In particular a comparison of two $K$-functionals at all dyadic
scales holds at every scale with at most twice the constant.

\begin{lemma}\label{lem:completion}
Assume the pointwise property. If $\DA\ne\{0\}$, the extended
Gagliardo norms on $\SB$,
\[
 N_0(z)=\sup_{n\in\Z}K_{B,n}(z),\qquad
 N_1(z)=\sup_{n\in\Z}2^nK_{B,n}(z),
\]
are finite precisely on $B_0,B_1$ respectively, and
$N_i(z)\le\|z\|_{B_i}\le M N_i(z)$ there for some $M\ge1$.
If $\DA=\{0\}$ or $\DB=\{0\}$, uniformity holds.
\end{lemma}
\begin{proof}
The suprema agree with those over all $t>0$ of $K_B(t,z)$
and $K_B(t,z)/t$ respectively by monotonicity.
If $N_1(z)<\infty$, write $z=a+b$ in $B_0+B_1$.
Then $N_1(a)<\infty$ and
$K_B(t,a)\le\min(\|a\|_{B_0},tN_1(a))$. For nonzero $d\in\DA$,
$K_A(t,d)\ge\min(1,t)K_A(1,d)$, so a multiple of $d$ dominates
$a$. Its realization forces $a\in\DB$, hence $z\in B_1$.
Reverse the endpoints for $N_0$. These suprema of continuous
norms are lower semicontinuous and dominate the sum norm, so
their finite domains are complete in them: take the sum limit
of a Cauchy sequence and apply lower semicontinuity to the
differences. The open mapping theorem gives $M$.

If $\DA=\{0\}$, the decomposition $x=x_0+x_1$ is unique,
with $K_A(t,x)=\|x_0\|_{A_0}+t\|x_1\|_{A_1}$.
For each nonzero source endpoint, a multiple of a fixed nonzero
vector there dominates each target of finite corresponding
$N_i$. This gives the same endpoint norm equivalence for that
index. Thus when only $x_i$ is nonzero use a norming functional
on $A_i$ to send it to $y$, at cost at most $M$, and set the
other map to zero. If both are nonzero, split $y$ at
$t=\|x_0\|_{A_0}/\|x_1\|_{A_1}$ with
$\|y_i\|_{B_i}\le3\|x_i\|_{A_i}$ and use independent rank-one
maps. Zero inputs need only the zero map.

For later use, if $x=x_0+x_1$, then
\begin{equation}\label{eq:floor}
 \alpha=\lim_{t\downarrow0}K_A(t,x)
 =\inf_{x=a+b}\|a\|_{A_0}
 =\dist_{A_0}(x_0,\DA).
\end{equation}
Indeed fix a decomposition before passing to the limit for
the upper bound; the reverse is immediate. When $\alpha>0$,
Hahn--Banach on $A_0/\cl{\DA}^{\,A_0}$ gives a functional
$F$ on the sum with $F(x)=1$, vanishing on $A_1$, of first
endpoint norm $1/\alpha$. Its definition is independent of
the decomposition. If $\DB=\{0\}$, domination and uniqueness
of the target decomposition give $\|y_0\|_{B_0}\le\alpha$ and
the reversed estimate for $y_1$ by taking limits. Use $F$
times $y_0$ and the reverse functional times $y_1$, omitting
zero terms. Their sum has couple norm at most one.
\end{proof}

Suppose from now until the end of Section~\ref{sec:repair}
that the pointwise property holds but uniformity fails.
For each $m\ge1$ choose a normalized dominated pair $(x_m,y_m)$
for which no couple map of norm at most $2^{m^2}$ satisfies
\begin{equation}\label{eq:approx}
 K_B(t,y_m-Tx_m)\le\tfrac14 K_A(t,x_m)\quad(t>0).
\end{equation}
Otherwise one bound would give this approximation for every
dominated pair by homogeneity. Iterate with the same input
and four times the residual as next output. Summing the
operators with coefficients $1,1/4,1/16,\ldots$ gives a
uniform exact solution, by completeness in couple norm and
convergence of the residual to zero in the sum.

\section{A compact space of scale tests}
Fix $d\in\DA$ of sum norm one. We work in two orientations:
$A^+=A$, $A^-=(A_1,A_0)$ and likewise for $B$. Recall
\[
 K_{A^-,j}=2^{-j}K_{A,-j}.
\]
Within one orientation suppress the sign and the chosen index
$m$, write $(x,y)=(x_m,y_m)$ and let
\[
 k_j=K_{A^\pm,j}(x),\qquad r_j=2^j k_j .
\]
Thus $k_0=r_0=1$, $k_j/2\le k_{j+1}\le k_j$ and
$r_j\le r_{j+1}\le2r_j$. Once and for all choose decompositions
$x=a_j^x+b_j^x$, $y=a_j^y+b_j^y$ with
$\|a_j\|_0\le2k_j$, $\|b_j\|_1\le2r_j$ for $j\ge0$.
Subscripts on norms refer to the oriented endpoints of the
appropriate couple.

\paragraph{Windows.}
Fix a large integer $P_0\ge8$. At position $p\ge P_0$ we may
start a window with integer data $1\le m\le p$, $64\le h\le p$.
Choose
\[
 p<l<q\le L<s<b,\qquad
 r_l\ge h r_p,\quad r_q\ge h r_l,\quad
 k_s\le k_L/h,\quad k_b\le k_s/h .
\]
Here $l,q$ are the successive first crossings; $L\ge q$ is
free and $s,b$ are again successive first crossings. If a
crossing is unavailable there is no such finite window.
Call $[p,b]$ the outer interval, $[l,s]$ the inner interval
and $[q,L]$ the test. Associate the blocks
\[
 u=b_b^x-b_p^x=a_p^x-a_b^x\in\DA,\qquad
 v=b_s^y-b_l^y=a_l^y-a_s^y\in\DB .
\]
In particular
\begin{equation}\label{eq:blocks}
 \begin{gathered}
 \|u\|_0\le4k_p,\quad\|u\|_1\le4r_b,\quad
 \|v\|_0\le4k_l,\quad\|v\|_1\le4r_s,\\
 x-u=a_b^x+b_p^x,\qquad y-v=a_s^y+b_l^y .
 \end{gathered}
\end{equation}

\paragraph{Schedules and their topology.}
Independently in each orientation place a blank or one window
at each $p$, requiring $p'-b\ge8$ for every later start $p'$
on that side. For fixed $p,m,h$ admitting $l,q$, the allowed
finite $L$ are unbounded exactly when $\alpha=\lim_{j\to\infty}k_j=0$:
indeed $k_b\le k_L/h^2$, and the converse follows by crossing.
In that case include a terminal symbol $L=\infty$, with
$s=b=\infty$ and no later start on that side. Give the lengths
the one-point compactification topology in this case and the
discrete topology otherwise. At each $p$ there are finitely
many choices of $(m,h)$, and the blank is isolated. This gives
compact metrizable zero-dimensional alphabets. Spacing is a
closed condition, since $b\to\infty$ as $L\to\infty$ and a
violation with a given later start is open.

Take this closed space of schedules times an auxiliary copy
of $\{0,1\}^{\N}$ and call the result $\Omega$. It is nonempty,
compact, metrizable, zero-dimensional and has no isolated
points, hence is a Cantor space. The extra bits do not alter
the blocks. Every nonempty open part contains a cylinder
specifying finite initial segments on both sides using only
blanks and finite windows, together with finitely many bits.
Indeed, terminal symbols can be replaced by sufficiently long
finite ones with later positions blank. A prefix may always
be continued by blanks. New starts are free beyond its last
position and all occupied outer ends, with the required spacing.

\paragraph{Weights and continuity.}
Order the windows separately on each side. Assign positive
coefficients $c_i$ recursively by
\begin{equation}\label{eq:weight}
 c_1 k_{p_1}=2^{-p_1/2},\qquad
 c_{i+1} k_{p_{i+1}}=
 2^{-(p_{i+1}-b_i)/2}c_i k_{b_i}.
\end{equation}
Each $k,r$ here uses its own window's index $m$ and orientation.
Thus $c_i k_{p_i}$ decrease by factors at least $16$, starting
at most $1/16$, and $c_1 r_{p_1}\ge16$,
$c_{i+1}r_{p_{i+1}}\ge16 c_i r_{b_i}$ whenever there is a
next start. For an infinite length put
$u=x-b_p^x$, $v=y-b_l^y$ in the oriented first endpoints.
These are the limits there of the finite blocks by
\eqref{eq:blocks} since $k_b,k_s\to0$.

Define, summing over both sides,
\[
 U=d+\sum_i c_i u_i,\qquad V=\sum_i c_i v_i .
\]
Each side converges absolutely in its oriented first endpoint.
In the sum norms
\begin{equation}\label{eq:small}
 \|U-d\|_{\SA},\ \|V\|_{\SB}\le a:=\tfrac{128}{15}\,2^{-P_0/2}.
\end{equation}
Both maps on $\Omega$ are continuous. On an infinite side
fix enough initial windows to control the geometric tail.
After a finite list ending without a terminal symbol, fixing
sufficiently many blanks makes the next initial weight
$c_i k_{p_i}$ arbitrarily small by \eqref{eq:weight}.
At a terminal symbol first fix the preceding finite list.
As its finite approximants grow, the tail after each such
approximant has oriented first norm at most
$(4/15)c_i k_{b_i}\to0$ by the same recurrence. This gives
continuity also at the compactifying points.

\section{Domination and recovery on the encoded intervals}
Choose $P_0$ so that
$2^{P_0/2}\ge16\max(1,\|d\|_{A_0},\|d\|_{A_1})$.

\begin{lemma}\label{lem:glue}
For every schedule, $K_B(t,V)\le40 K_A(t,U)$ at every $t>0$.
If $TU=V$ with $\|T\|\le C$, then on every finite test in its
own orientation,
\begin{equation}\label{eq:test}
 K_{B^\pm,j}(Tx_m-y_m)\le \frac{6(C+1)}{h}\, k_j
 \qquad(q\le j\le L).
\end{equation}
\end{lemma}
\begin{proof}
Fix a finite window with coefficient $c$. For either vector,
earlier terms on this side have total oriented second norm
at most $(4/15)c r_p$ by \eqref{eq:blocks} and
\eqref{eq:weight}. The opposite side contributes at most
$4/15\le (4/240)c r_p$ in this norm. The seed $d$ costs at
most $c r_p/16$. Thus the combined head costs at most $c r_p$.
The later terms on this side have total oriented first norm
at most $(4/15)c k_b\le c k_b$. These estimates allow a
terminal window among the later or opposite terms.

For $l\le j\le s$, in oriented notation it follows that
\begin{align*}
 K_{A^\pm,j}(U-cx)&\le3c(k_b+2^{-j}r_p)\le (6/h)c k_j,\\
 K_{B^\pm,j}(V-cy)&\le3c(k_s+2^{-j}r_l)\le 6c k_j.
\end{align*}
The second estimate improves to $(6/h)c k_j$ on $[q,L]$.
This proves \eqref{eq:test} by the triangle inequality.
Also $K_{A^\pm,j}(U)\ge c k_j/2$ and
$K_{B^\pm,j}(V)\le7c k_j$ on the inner interval.

For the global comparison first take a schedule with no
terminal symbols. Place its inner intervals on $\Z$ as
$[l,s]$ for the positive side and $[-s,-l]$ for the negative
side. In a gap containing $n$, let $e$ be the preceding right
edge and $f$ the following left edge, omitting either if absent.
The terms of $V$ up to and including the window ending at $e$
have total original second norm at most $10\cdot2^e K_{A,e}(U)$.
Indeed for a positive edge $e=s$ they cost at most $5c r_s$;
for a negative edge $e=-l$ they cost at most $5c k_l$ by
the later-tail estimate, and $2^e K_{A,e}=K_{A^-,l}$.
Likewise the terms from the window beginning at $f$ onward
have total original first norm at most $10 K_{A,f}(U)$:
for $f=l$ use $5c k_l$, and for $f=-s$ use $5c r_s$ and
$K_{A,f}=2^s K_{A^-,s}$. These groups exhaust $V$; a missing
group costs zero. Thus $K_{B,n}(V)\le20K_{A,n}(U)$ by the two
monotonicities, also in unbounded gaps. The empty schedule
has $V=0$. Combining with the inner intervals and passing
from dyadic to all scales gives the factor $40$. Continuity
extends it to all schedules.
\end{proof}

\begin{lemma}\label{lem:marker}
For any prescribed neighborhood of $(d,0)$ we may choose $P_0$
and embed $\Omega$ homeomorphically into it as normalized
dominated pairs. If some cost sublevel on this image contains
a nonmeager BP subset, then in a nonempty finite-symbol cylinder
$O$ a comeager set of schedules admits $TU=V$ with a common
finite bound $C$.
\end{lemma}
\begin{proof}
Choose $0\ne e\in\DB$, $\varphi\in\SB^*$ with $\varphi(e)=1$,
and let $M_e=\max_i\|e\|_{B_i}$. Let $\xi:\Omega\to[0,1]$
be a continuous injection. Write $s_0=\|U\|_{\SA}\in[1-a,1+a]$.
Choose $\kappa>0$ small and $P_0$ sufficiently large so that
$a<1/2$ and $[\kappa(1+a)+\|\varphi\|a]M_e\le1-a$. Define
\[
 \theta=\kappa s_0\xi-\varphi(V),\qquad
 \Phi=\left(\frac U{s_0},\frac{V+\theta e}{41s_0}\right).
\]
Since $|\theta|M_e\le s_0$, we have
$K_B(t,\theta e)\le s_0\min(1,t)\le K_A(t,U)$.
Lemma~\ref{lem:glue} gives domination. By \eqref{eq:small}
both displacements from $(d,0)$ tend uniformly to zero as
$\kappa,a\to0$. The evaluation of $\varphi$ on the second
coordinate is $\kappa\xi/41$. Hence the continuous map is
injective, thus a homeomorphism onto its compact image. This
last point matters: continuous preimages alone need not
preserve the Baire property.

Pull back the nonmeager BP subset of $\{\gamma\le D\}$.
It is comeager on some nonempty open part, which we may
shrink to a cylinder $O$ as above. For each schedule in that
subset take a realizer $S$ for $\Phi$ of norm at most $D+1$.
Choose $f_U\in\SA^*$ with $f_U(U)=1$ and norm $1/s_0$.
Then $T=41S-f_U\otimes(\theta e)$ sends $U$ to $V$ with
norm at most $C=41(D+1)+1$. Here $(f\otimes v)z=f(z)v$.
No measurable choice of operators is involved.
\end{proof}

\section{Covering both tails with the same operators}
Assume that $O,C$ as in Lemma~\ref{lem:marker} exist, and
fix a sequence of relatively open dense subsets of $O$ whose
intersection consists of schedules with the stated realizations.
Set $\eta=1/100$ and choose integers
\[
 h\ge\max(64,12(C+1)/\eta),\qquad N\ge2(C+1)/\eta .
\]
Choose $m$ arbitrarily large, at least $P_0,h$, beyond all
specified start positions in $O$ and at least eight beyond
all occupied outer ends in that prefix. We seek tests of this
one pair $(x,y)=(x_m,y_m)$, with this fixed $h$, starting at
$p=m$ on each side. Write
\[
 B_*=4h^2 2^m,\qquad D_*=16h^2 .
\]

\paragraph{The useful intervals.}
Classify each orientation separately, with
$\alpha=\lim k_j$ and $R=\lim r_j$ as $j\to\infty$.
Seek the first crossings $l,q$ from $p=m$.
\begin{description}
\item[I.] If either crossing fails, $R\le B_*$, and no test
is needed. Indeed $r_p\le2^m$ and each successful first
crossing overshoots by a factor at most two.
\item[II.] If both exist, $r_q\le B_*$. When $\alpha>0$
and $k_q<D_*\alpha$, no test is needed either.
\item[III.] If $\alpha>0$ and $k_q\ge D_*\alpha$, take
$L$ last with $k_L\ge D_*\alpha$, so
$D_*\alpha\le k_L<2D_*\alpha$. Require $[q,L]$.
\item[IV.] If $\alpha=0$, $R<\infty$ and $q$ exists,
take $L\ge q$ with $r_L\ge R/2$ and require $[q,L]$.
\item[V.] If $\alpha=0$ and $R=\infty$, require the entire
tail $[q,\infty)$.
\end{description}
Cases III--V are active. In III the first $s>L$ with
$k_s\le k_L/h$ exists and $k_s>k_L/(2h)$; hence $k_s/h>\alpha$
and the last crossing $b$ exists. In IV and V any finite
$L\ge q$ permits both right crossings. In V the two left
crossings can also be found from any later start.

\begin{lemma}\label{lem:fuse}
There is a single couple map $T$ of norm at most $C$ such
that $z=y-Tx$ satisfies, in each active orientation,
\begin{equation}\label{eq:good}
 K_{B^\pm,j}(z)\le\eta k_j
 \quad\text{at every required index }j .
\end{equation}
\end{lemma}
\begin{proof}
We choose $N$ schedules in the prescribed dense intersection
so that at every required index on either side at least $N-1$
have a finite test of our $m,h$ covering it. Repetitions are
allowed. For III and IV fix the indicated window in all schedules,
leaving intervening starts blank. If neither side is V, finish
by Baire in the resulting nonempty cylinder.

On each V side start a pending window in each schedule,
with common $p=m,l,q$ but as yet unspecified $L$. Its side's
frontier is initially $q$. Cycle through the schedules in
rounds; in round $i$ each meets the $i$th dense open set.
At a visit to a schedule, on every V side finalize its pending
window with $L$ the current frontier, using the prescribed first
crossings $s,b$. Fill the as yet unspecified intervening starts
with blanks. Fix prefixes on both sides and the auxiliary bits
through at least position $i$, respecting all earlier decisions
and occupied intervals. This gives a nonempty open cylinder.
Refine it inside the required dense open set to another
finite-symbol cylinder with full prefixes, as is possible by
Section~3. On every V side of this schedule restart a pending
window after this entire prefix, beyond the frontier and
with spacing at least eight from every occupied outer end.
Take the fresh $q$ as the new frontier on that side. All
starts used for our tests satisfy $p\ge m\ge h$.

To see the invariant, just before a visit all pending left
test ends $q_i$ on a V side are at most its frontier $F$.
If the new frontier is $F'>F$, each \emph{other} schedule
still has its pending window, which will be finalized with
right test end at least $F'$. It therefore covers $[F,F']$.
Only the visited schedule can miss an index in this gap.
The frontiers tend to infinity, and each pending window
eventually becomes a finite one. The nested prefixes give
actual schedules meeting all the requirements; the argument
works simultaneously when both sides are V.

Average the $N$ realizing operators. At each required index,
Lemma~\ref{lem:glue} bounds the error of each good operator
by $\eta k_j/2$. Any exceptional one costs at most $(C+1)k_j$
by domination. Convexity gives \eqref{eq:good}. In either
orientation at \emph{all} indices we still have
$K_{B^\pm,j}(z)\le(C+1)k_j$.
\end{proof}

\section{Endpoint repairs}\label{sec:repair}
We finish the proof of Theorem~\ref{thm:cantor}. Put
\[
 J=20(M+1)(C+1)(B_*+D_*+1),
\]
where $M$ is from Lemma~\ref{lem:completion}. Reversal
interchanges the two extended norms, so the same $M$ works.

\begin{lemma}\label{lem:repair}
In either orientation there is a decomposition $z=a+b$ in
its two target endpoints with $\|a\|_0,\|b\|_1\le J$, and
a couple map $W$ of norm at most $J$, such that
\begin{equation}\label{eq:repair}
 K_{B^\pm,j}(a-Wx)\le5\eta k_j\qquad(j\in\Z).
\end{equation}
\end{lemma}
\begin{proof}
For $\alpha>0$ use the oriented functional $F$ from
\eqref{eq:floor}. A normer $f_L$ for $K_{A^\pm,L}$ scaled to
$f_L(x)=1$ has endpoint norms at most $1/k_L$ and $1/r_L$.
When $R<\infty$, the global bound on $z$ and
Lemma~\ref{lem:completion} imply $z$ is in the oriented second
endpoint with $\|z\|_1\le M(C+1)R$.

In I take $a=0,b=z,W=0$. In II split at $q$ with
$\|a\|_0\le2(C+1)k_q$ and $\|b\|_1\le2(C+1)r_q$;
take $W=F\otimes a$, of cost at most $2(C+1)D_*$.
Both give zero error.

In the active cases use \eqref{eq:good} at $q$ to split with
$\|a\|_0\le2\eta k_q$, $\|b\|_1\le2\eta r_q$. In V take
$W=0$. For $j\le q$ use $\|a\|_0\le2\eta k_j$; for $j\ge q$
write $a=z-b$ and use \eqref{eq:good} and
$2^{-j}r_q\le k_j$, giving $3\eta k_j$.

In III and IV also split $z=u+v$ at $L$ with
$\|u\|_0\le2\eta k_L$ and $\|v\|_1\le2\eta r_L$.
In III take $W=F\otimes u$, of cost at most $4\eta D_*$;
it vanishes on the second source endpoint. In IV, $z,v$
are in the second target endpoint, so $u\in\DB$ and
\[
 \|u\|_1\le M(C+1)R+2\eta r_L
 \le (2M(C+1)+2\eta) r_L .
\]
Take $W=f_L\otimes u$, of cost at most $2M(C+1)+2\eta$
after dividing the second estimate by $r_L$. Thus $J$ bounds
$\|W\|,\|a\|_0,\|b\|_1$ since $k_q\le1$ and $r_q\le B_*$.
In either case $Wx=u$.
For $j\le q$ bound $a-u$ in the first norm by $4\eta k_j$.
For $q\le j\le L$ use $a-u=z-b-u$ and \eqref{eq:good},
giving $5\eta k_j$. For $j\ge L$ use $v-b$ and the second
norm times $2^{-j}$, giving $4\eta k_j$.
\end{proof}

\begin{proof}[Conclusion of the Cantor test]
Relabel the two decompositions in original endpoint order:
\[
 z=a^++b^+=a^-+b^-,\qquad a^\pm\in B_0,\quad b^\pm\in B_1 .
\]
Thus \eqref{eq:repair} controls $a^+-W^+x$ and $b^--W^-x$
on all original dyadic scales: reversal negates the index and
multiplies both sides by the same factor. The middle difference
$w=b^+-b^-=a^--a^+$ belongs to $\DB$ with both norms at most
$2J$. Take $f\in\SA^*$ of norm one with $f(x)=1$, and put
\[
 T_*=T+W^++W^-+f\otimes w .
\]
Its norm is at most $C+4J$, and
$y-T_*x=(a^+-W^+x)+(b^--W^-x)$. Thus its residual is bounded
in the $K$ comparison by $10\eta$ at dyadic scales, hence by
$20\eta=1/5$ at all scales. For fixed $C,M,h$,
$C+4J=O(2^m)<2^{m^2}$ for large $m$. This contradicts
the choice excluding \eqref{eq:approx} and proves
Theorem~\ref{thm:cantor}.
\end{proof}

\section{When a common bound is automatic}

\begin{lemma}\label{lem:projection}
Let $X$ satisfy either generator condition in
Theorem~\ref{thm:positive} and let $p_n$, $n\in\Z$, be
equivalent norms on $X$, with $p_0$ its given norm. Every
countable set in $X$ lies in the range of a projection $P$
with separable range and $p_n(Px)\le p_n(x)$ for all $n,x$.
\end{lemma}
\begin{proof}
We give the simultaneous version of a standard separable
projection argument; compare \cite[Section 3.2]{Ku}.
Write $K$ for the linearly dense generating set. Start with
the given countable seed; in the countable-support case start
instead with countably many members of $K$ whose closed span
contains the seed. At each stage and for each $n$, take
countably many functionals in the $p_n$-dual unit ball norming
the closed span of the current seed in $p_n$, by Hahn--Banach
on a dense set of unit vectors. Retain all previous choices.
All functionals are in $X^*$ since the norms are equivalent.

In the weakly compact case add to the seed countably many
points of $K$ whose joint evaluations under the functionals
chosen so far are dense in the image of $K$ in the countable
product of scalar lines. In the other case add all points of
$K$ on which some chosen functional is nonzero. Repeat through
countably many stages. Let $E$ be the closed span of the final
seed. For each $n$ the union $F_n$ of the corresponding
functionals norms $E$ in $p_n$ by density.

For each $k\in K$ there is a $y\in E$ agreeing with $k$ on
all these functionals. In the weakly compact case every finite
set of evaluations can be approximated on $K\cap E$ by the
stage construction. This intersection is weakly compact
since $E$ is weakly closed, giving simultaneous equality.
In the other case take $k$ itself if selected, zero otherwise.
Agreement on $F_0$ determines $y$ uniquely in $E$; it also
ensures the assignment respects all linear relations and
extends by linearity to a $p_0$-contraction on the span of
$K$. Extend by continuity to $X$. It still preserves all the
evaluations, so fixes $E$ and is contractive for each $p_n$.
\end{proof}

\begin{lemma}\label{lem:category}
If a Cantor space is covered by countably many projections of
closed sets in its products with complete separable metric
spaces, one projection contains a nonmeager BP subset.
\end{lemma}
\begin{proof}
This is the category argument for analytic sets. By Baire,
some closed relation $L\subset P\times Z$ has nonmeager
projection. Starting with $Z_\varnothing=Z$, recursively cover
each closed set $Z_s$ by countably many closed children
$Z_{si}\subset Z_s$ of diameter at most $2^{-|s|-1}$, using
separability. Write $A_s$ for the projection of
$L\cap(P\times Z_s)$. Let $V_s$ be the union of open sets
on which $A_s$ is meager and $U_s=P\setminus\cl{V_s}$.
By second countability and the nowhere dense boundary of
$V_s$, $A_s\setminus U_s$ is meager. Also $U_s\subset\cl{A_s}$
and $U_\varnothing$ is nonempty. The child $U_{si}$ lie in
$U_s$ with dense union there: otherwise in a nonempty open
part all $A_{si}$ and hence $A_s$ would be meager.
Discard the countably many nowhere dense differences
$U_s\setminus\bigcup_i U_{si}$. Each remaining point of
$U_\varnothing$ has a branch along which it lies in
$\cl{A_s}$ at every stage. Approximate it along this branch
by first coordinates from $L$ with witnesses in the nested
$Z_s$. The witnesses are Cauchy, so completeness and closedness
give a witness at the point itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
Suppose uniformity fails and take $P$ from
Theorem~\ref{thm:cantor}. By Lemma~\ref{lem:completion},
a linear map $T:\SA\to\SB$ satisfying
\begin{equation}\label{eq:dyadic}
 K_{B,n}(Tx)\le D K_{A,n}(x)\qquad(n\in\Z,\ x\in\SA)
\end{equation}
is a couple map of norm at most $MD$: take the corresponding
suprema for each endpoint. Only the target needs the completion
estimate. Conversely every couple map of norm at most $D$
satisfies \eqref{eq:dyadic}.

Under the generator hypotheses, apply Lemma~\ref{lem:projection}
to countable dense subsets of the two coordinate images of $P$,
using all dyadic norms. Obtain projections $P_A,Q_B$ with
separable ranges $E,F$ fixing these images. For each positive
integer $D$ code the linear maps $S:E\to F$ with
\[
 K_{B,n}(Se)\le D K_{A,n}(e)\qquad(e\in E,\ n\in\Z).
\]
These are the \emph{ambient} norms restricted to the ranges.
The $n=0$ bound puts the maps in a complete separable metric
space for pointwise norm convergence: record their values on
a countable dense linear subspace over the rationals (Gaussian
rationals in the complex case). Linearity over this field
and the bound are closed conditions in a countable product
of copies of $F$, and give unique continuous linear extensions.
The bound implies joint continuity of evaluation, so the
other inequalities are closed as well.

The relations $Sx=y$ on $P$ times these code spaces are closed.
Their projections cover $P$: an original realizer $T$ gives
$Q_B T|_E$ for sufficiently large $D$. In reverse a coded
witness gives $S P_A$ satisfying \eqref{eq:dyadic} on the
whole sum and realizing the pair. The projection $P_A$ need
not by itself be a couple map. Thus the projections are
contained in the corresponding sublevels of cost $MD$.
Lemma~\ref{lem:category} contradicts Theorem~\ref{thm:cantor}.

If instead $\SB$ is reflexive, all maps satisfying
\eqref{eq:dyadic} form a compact space in pointwise weak
convergence. Indeed use the product over $x\in\SA$ of weakly
compact sum balls of radius $D\|x\|_{\SA}$ and impose linearity
and the weakly closed convex norm constraints. Evaluation is
jointly weakly continuous as the input varies in norm, by the
uniform sum bound. The closed realization relations now have
closed projections, one with interior by Baire, again impossible.
\end{proof}

The last argument also works for a Hausdorff vector topology
on $\SB$ coarser than the norm topology in which the sum unit
ball is compact and all dyadic norm sublevels are closed.
If the two endpoint unit balls are compact in a common such
coarser Hausdorff vector topology, the needed compactness and
closedness follow directly. For each $t>0$, the continuous
image
\[
 \{\lambda b_0+(1-\lambda)b_1/t:0\le\lambda\le1,\
       \|b_i\|_{B_i}\le1\}
\]
is compact, lies in the $K_B(t,\cdot)$ unit ball and contains
its open unit ball, hence equals the closed ball. This statement
requires a compatible topology, not merely individual dual
representations.

\section{One fixed output and a single exact profile}
We illustrate the category conclusion in the real example of
\cite{OC}. Only this section uses that construction. Here the
bad set can be chosen with \emph{all} $K$-functionals equal,
and with a fixed output. We do not claim this strengthening
for every nonuniform pair, nor the localization near $(d,0)$
for this particular family.

Use the notation of \cite[Sections 2--6]{OC}. The regular part
is $R=c_0(\N;\ell^2(\{0,1,\ldots\}))$, the second endpoint
uses weights $4^n$ in the squared Hilbert norm, and $P_m$
inserts a scalar sequence in column $m$. Let $E$ be the
positive squares, $\pp$ the ultrafilter of that construction,
$h_n=2^{-n/2}\one_E(n)$ and $y=P_0 h$. For
$\omega\in\Omega'=\prod_{n\in E}\{0,\ldots,n\}$ define
$x_\omega(n)=h_n f_{\omega_n}$ on $E$, zero elsewhere,
with $f_m$ the column unit vector. These inputs form a Cantor
set: the map is injective and continuous by decay of $h$.
All have the $K$-functional of $y$ by \cite[Lemma 5.1]{OC}.

\begin{proposition}\label{prop:fixed}
Put $\gamma_\omega=\gamma(x_\omega,y)$. For each real $D\ge2$
both $\{\gamma_\omega\le D\}$ and its complement meet every
nonmeager BP subset of $\Omega'$. The same holds for existence
of a realizer of norm at most $D$ and its negation.
\end{proposition}
\begin{proof}
Put $B_k=\{n\in E:\omega_n=k\}$ and
$\Pi_k=\{\omega:B_k\in\pp\}$. We show
\[
 \omega\in\Pi_k\quad\Longrightarrow\quad k+1\le\gamma_\omega\le k+2
\]
with a realization within the upper bound. For the lower bound
follow any realizer by the extended column-zero read, giving
$T:A_0\to Y$ as in \cite[Section 6]{OC}. In the sparse expansion
replace $P_m e_i$ by $P_{\omega_i}e_i$ at each $i\in E$.
The two unit norms $1,2^i$ are unchanged, so the same estimate
gives $(\rho T P_{\omega_n}e_n)_n\to1$ along $E$. On $B_k$
this is the fixed column $k$. For $k\ge1$,
\cite[Proposition 3.4 and (5)]{OC} applied to $TJ_k$ and the
unit difference give the lower bound; for zero use equality
of the nonzero profiles.

For the upper bound read the selected coordinate on $E$ and
zero off $E$. On the space of column pairs $(a,b)$ of
\cite[Section 5]{OC}, take $j^{-1}(a_k-kb_k)$ restricted to
$B_k$ in the base of $Y$, plus
$\sum_{m\ne k,\ B_m\ne\varnothing}i_{P_{B_m}}(a_m)$.
Here $P_{B_m}$ denotes the scalar mask, an allowed label since
$B_m\notin\pp$ for $m\ne k$. For each ordinary column set
\[
 d_m=\dist_X(a_m,c_0)=\limsup_n |a_m(n)|,\qquad
 g_m=\operatorname{sgn}(a_m)\min(|a_m|,d_m),\qquad h_m'=a_m-g_m .
\]
These operations are coordinatewise; $h_m'\in c_0$ and hence
$g_m\in X$. The errors have total norm at most $\sum_m d_m$.
The masked base terms from $h_m'$ converge by disjoint supports
and $\|h_m'\|\le\|a_m\|\to0$ by the uniform column tails.
Including the exceptional column, the base part has norm at most
$(k+1)\|(a,b)\|$. The sum of errors costs at most $\|(a,b)\|$.
The original linear series thus gives a bounded read, contractive
on $R$ and on the weighted restriction. Extend by
\cite[Lemma 3.1]{OC} at scale one and insert in column zero.

Each $\Pi_k$ meets every nonmeager BP subset. In a cylinder
where the subset contains an intersection of open dense sets,
begin two sequences with a common prefix reaching beyond $k$.
Extend one through a finite block to meet the next dense
requirement, filling the same new positions in the other
sequence by $k$. Reverse roles to meet that requirement for
the other, extending by at least one position each time.
Both limits belong to the subset and their $k$-fibers cover
a tail of $E$, so at least one belongs to $\Pi_k$. Use
$\Pi_0$ and then $\Pi_k$ with $k+1>D$.
\end{proof}

Thus neither side of each such threshold has BP on any
nonempty open piece. The bounds on $\Pi_k$ are not asserted
to be exact costs there.

\clearpage
\section*{Verification guide}
The four Lean modules in the accompanying package address
different links in the argument. Their hypotheses mark where
the mathematical proof above supplies information. The
formal statements, rather than the names of the files, specify
what was checked.

\begin{description}
\item[Windows.] The two weight recurrences give opposite
geometric budgets. The formal estimates combine these with
the local splitting inequalities, convert reversed edges and
bound the error on a test. They do not construct the series
as vectors of a Banach space.
\item[Fusion.] Starting from rules for extending and refining
finite prefixes, the proof constructs the cyclic visits and
establishes the one-exception bound for each required index.
The concrete topology and the existence of the local
extensions are supplied in Sections 3 and 5.
\item[Repairs.] The checked inequalities use the endpoint
budgets and split data. They handle the five cases, reversal,
the sign of the middle correction and the final contradiction.
The existence of normers and the completeness arguments are
external.
\item[Projection.] The proof uses abstract norming and
representative conditions, restricted ambient estimates and
a countable tree of closed witnesses. It does not derive
weak compactness or construct the Polish operator spaces
from first principles.
\end{description}

For a different check, the finite programs use exact rational
arithmetic. They test weighted sequence spaces on both sides
of scale one, prefix schedules with delayed right ends,
rank-one repairs on finite models, and recovery after inserting
a separating marker. Each program includes a deliberate error
that the check must reject. The package guide gives commands,
expected output and the correspondence to this source.
These tests cannot establish a category assertion about
an infinite set. Neither the formal nor the finite checks
certify the manuscript as a whole.

\paragraph{Provenance and reproducibility.}
OpenAI language models developed the arguments, assisted with literature searches and drafted the text. Separate AI reviews checked the mathematics. This preprint has not undergone human peer review.
The \href{https://github.com/JA20261201/MATH/tree/6413d78b57686aeaa1c2fbdda1dffbc9e7e263bb/publications/2027-01-04/groups/AutomaticBounds}{versioned verification package}
contains local Lean proofs with explicit inputs and finite Python checks, not a formalization of the entire manuscript. The statements and proofs are unchanged from the source in that package.

\end{document}